\documentclass[11pt]{article}
\usepackage[a4paper,margin=26mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}

\newcommand{\R}{\mathbb R}

\newcommand{\diag}{\operatorname{diag}}
\newcommand{\norm}[1]{\left\|#1\right\|}

\title{Finite tensor-wave observation limits in a mixed curvature-gradient gravity model}
\author{Lin Tao\\Independent Researcher, Shanghai, China\\\texttt{lintao\_mailbox@163.com}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We consider smooth curvature-gradient action corrections compatible with the same mixed Einstein--FLRW matter histories, observed through finitely many calibrated tensor-wave amplitudes. Every predetermined list of $n$ scalar start--time samples has an exact common-record pair with simultaneous action, kinetic and friction separations of orders $n^{-r},n^{-(r-1)},n^{-(r-1)}$ under a fixed $C^r$ action cap. On a fixed local small-cap configuration, the orders match achievable errors from an explicit finite menu. A physical mixed-derivative identity and a three-trace lifting give the upper without a derivative observation oracle. Higher-order anisotropic raw microtags extend the matched finite-budget orders to a quantified positive-noise strip; the optimal noise dependence is not claimed. The results distinguish finite-record nonidentifiability from continuum observation and concern only the stipulated physical model.
\end{abstract}
\section{Physical model and observation budget}
We study the action with gravitational integrand $R+F(R,Z)$, where $R$ is scalar curvature and $Z=\nabla_aR\nabla^a R$, metric signature $(-+++)$, and two independent shift-symmetric scalar matter fields with kinetic terms $X_1^3$ and $X_2^4$. The Einstein coupling $\kappa>0$ and matter histories are fixed and known. Here $X=-\tfrac12\nabla_a\phi\nabla^a\phi$; for a homogeneous kinetic monomial $X^p$, the pressure and density have ratio $1/(2p-1)$. In the positive mixed expanding spatially flat Einstein--FLRW chamber write
\[
 x=\kappa\rho_1>0,\quad y=\kappa\rho_2>0,\quad S=x+y,\quad H=\sqrt{S/3}.
\]
The background equations give
\begin{gather}
 R=2x/5+4y/7,\quad A_0=12x/25+32y/49,\quad Z=-3SA_0^2,\\
 V=-H\left(\tfrac{18}{5}x\partial_x+\tfrac{24}{7}y\partial_y\right),\quad
 W=\tfrac47\partial_x-\tfrac25\partial_y .
 \label{eq:fields}
\end{gather}
In particular $V$ is the physical time derivative, $VR=-3HA_0$, $WR=0$, and $WZ<0$. The latter follows from $WS>0$, $WA_0>0$, and $S,A_0>0$. Use coordinates
\[
 z=R,\qquad \xi=\log y-\tfrac{20}{21}\log x .
\]
At each $z>0,\xi\in\R$, the strictly increasing relation
$z=2x/5+(4/7)e^\xi x^{20/21}$ fixes a unique positive $x$ and hence $y$; its derivative does not vanish. Thus these are smooth coordinates, $V=v\partial_z$, $W=w\partial_\xi$ with $v=VR\ne0$ and $w=W\xi\ne0$.

Take fixed nested nondegenerate attained compact invariant rectangles $J\subset\operatorname{int}J_m\subset\operatorname{int}J_+$ in $(R,Z)$ within a fixed strict positive coordinate box, with a smooth larger box for margins. Allowed corrections $F$ are smooth real, $\norm{F}_{C^r}\le M$ for a fixed integer $r\ge5$ and $M>0$, and the corrected field equations exactly match the given Einstein metric and matter histories on $J_+$. Write
\[
 U=F_R-2\nabla_a(F_Z\nabla^a R),\quad K=1+U\ge\mu>0,\quad g=VU.
\]
Assume strict GR slack, $\mu<1$ and positive $M$. For every available starting state in $J_m$ the true calibrated tensor polarization at fixed nonzero $k$ is observed as a scalar $h(t)$ with $h(0)=0$, $h'(0)=1$, $a(0)=1$, over a short common horizon $T_0$ within $J_+$. At different starts the known background scale factor is reset to 1, consistently with the stipulated measurement protocol. A menu is any predetermined list of $n$ actual scalar values $h(s_i,t_i)$, $s_i\in J_m$, $0\le t_i\le T_0$, with independent deterministic absolute errors at most $\delta$. Repeats are allowed. A targetwise minimax risk is the infimum over such menus and estimators of the worst uniform target error on $J$. No derivative observations or measurements of auxiliary field variables are available.

\begin{theorem}[Exact finite-menu lower]\label{thm:lower}
For every fixed permitted geometry and prior as above and every predetermined $n\ge1$ scalar menu, there are two genuine smooth corrections $F_+=-F_-$ with identical exact finite records but simultaneous separations
\[
 \norm{F_+-F_-}_{C(J)}\ge c(n+1)^{-r},\quad
 \norm{U_+-U_-}_{C(J)},\ \norm{g_+-g_-}_{C(J)}
   \ge c(n+1)^{-(r-1)} .
\]
The same fixed prior and positive constant (reduced if needed) work for all menus and $n$. Consequently the target risks have at least half these orders, for any noise level.
\end{theorem}
\begin{theorem}[Matching local upper and sufficient noisy bounds]\label{thm:upper}
On a fixed sufficiently small nondegenerate attained geometry about $(x,y)=(1,1)$ and fixed sufficiently small positive $C^r$ cap $M$, with the same GR slack, there is for all large $n$ and small $\delta\ge0$ a predetermined legal scalar menu of at most $n$ values with
\begin{align}
 \operatorname{risk}(F)&\le C\max\{n^{-r},\delta^{(r-2)/(r+3)}\},\\
 \operatorname{risk}(U),\operatorname{risk}(g)
   &\le C\max\{n^{-(r-1)},\delta^{(r-1)(r-2)/(r(r+3))}\}.
 \label{eq:upper}
\end{align}
At $\delta=0$, and in the sufficient strip $\delta\le c n^{-r(r+3)/(r-2)}$, the bounds match Theorem~\ref{thm:lower} in order on this same configuration. The strip is not asserted to be necessary, nor \eqref{eq:upper} to give sharp dependence on $\delta$ outside it.
\end{theorem}
The upper requires local nondegeneracy and a small action cap, unlike the finite exact alias construction. Both theorems concern arbitrary-pair deterministic error, not specifically discrimination of GR from a single alternative. They do not apply to finitely many whole waveform functions, adaptive menu selection, unknown matter or a general gravitational law.

\section{Exact homogeneous and tensor equations}
For clarity we derive the identities used by both proofs. Varying the correction integrand gives the metric correction tensor
\[
 E_{ab}=-\tfrac12g_{ab}F+F_Z R_aR_b+U R_{ab}
       +(g_{ab}\Box-\nabla_a\nabla_b)U .
\]
Indeed $\delta Z=R_aR_b\delta g^{ab}+2\nabla^a R\nabla_a\delta R$, and integrating the second term by parts yields the multiplier $U$ of $\delta R$. The usual integration of the Ricci variation gives the displayed second derivative terms. On the homogeneous background $\dot H=R/6-2S/3$, $H^2=S/3$, the only independent correction components are temporal and spatial diagonal. In terms of $g=VU$, they are
\begin{align*}
 E_{00}&=F/2+p^2F_Z-3(\dot H+H^2)U+3Hg,\\
 E_{ij}/g_{ij}&=-F/2+(\dot H+3H^2)U-Vg-2Hg,
 \qquad p^2=-Z=(VR)^2.
\end{align*}
With $A=(R+2S)/3$ and $B=(R-4S)/3$, setting these to zero is equivalent to
\begin{equation}\label{eq:physical}
 F=AU-2Vg-4Hg,\qquad p^2F_Z=BU+Vg-Hg.
\end{equation}
After eliminating $Vg$ and using $WF=F_ZWZ$, put $Y=(U,g)^T$ and obtain
\begin{gather}
 Y_z=M_0Y+d_0F,\qquad F_\xi=cF+\beta Y,\label{eq:goursat}\\
 M_0=\frac1v\begin{pmatrix}0&1\\ A/2&-2H\end{pmatrix},
 \quad d_0=\begin{pmatrix}0\\-1/(2v)\end{pmatrix},
 \quad (c,\beta)=\frac{WZ}{wp^2}\left(-\tfrac12,\tfrac{R-2S}{2},-3H\right).
 \nonumber
\end{gather}

We need the converse, since $U$ and $g$ cannot be treated as free artificial observation variables. Any smooth solution of \eqref{eq:goursat} satisfies $g=VU$ and both identities \eqref{eq:physical}, with actual $F_Z$. Let $U_{\rm def}=F_R-2\nabla_a(F_Z\nabla^aR)$. The homogeneous divergence, $VZ=-2(VR)V^2R$, and the chain rule give
\[
 (VR)U_{\rm def}=VF+2V(p^2F_Z)+6Hp^2F_Z.
\]
Substitute \eqref{eq:physical}, in particular $F+2p^2F_Z=(R-2S)U-6Hg$, and subtract $(VR)U$. The result is
\[
 (VR)(U_{\rm def}-U)=(-2VS+6HB)U+
                   (R-2S-6VH-6H^2)g=0
\]
using $VS=H(R-4S)$, $VH=R/6-2S/3$. Since $VR\ne0$, $U_{\rm def}=U$. Thus solutions are exact same-background actions, not a linearization of the homogeneous equations.

For the transverse traceless perturbation of the spatial metric write the mixed polarization matrix as $h^i{}_j$. Its first scalar curvature perturbation and the perturbation of $Z$ vanish (the background scalar is homogeneous and the tensor perturbation is traceless, transverse and purely spatial). The scalar multipliers have zero first tensor perturbation: the divergence in $U$ is that of a homogeneous temporal vector, and the tensor variation of its temporal component and volume determinant vanishes. For a Fourier polarization, the mixed spatial Ricci variation is
$\tfrac12(h''+3Hh'+k^2a^{-2}h)$, whereas the mixed connection variation in
$-\nabla^i\nabla_jU$ gives $\tfrac12(VU)h'$. This follows by expanding $g^{ik}\Gamma^0_{kj}=H\delta^i_j+\tfrac12(h')^i{}_j$ to first order. The homogeneous scalar matter stress is proportional to $\delta^i_j$ in mixed spatial indices and has zero tensor variation. Adding the Einstein term to the correction tensor therefore gives the actual calibrated equation
\begin{equation}\label{eq:tt}
 h''+(3H+g/K)h'+k^2a^{-2}h=0.
\end{equation}
Equivalently for the unobserved physical momentum $P_h=Kh'$,
\begin{equation}\label{eq:momentum}
 h'=P_h/K,\qquad P_h'=-3HP_h-K k^2a^{-2}h,\qquad
 (h(0),P_h(0))=(0,K(s)).
\end{equation}
This cancellation is exact. Single-scalar Horndeski perturbation theory provides a distinct related context (e.g.\ Bellini and Sawicki \cite{BS}); here the needed identities are specialized to the actual action and the stipulated physical histories.

\section{Constructing a genuine antipodal family}
Let $z_*,\xi_*$ be interior coordinates of a fixed product subrectangle in $J$. On the fixed larger coordinate box prescribe mixed data
$F(z,\xi_*)=f_0(z)$, $Y(z_*,\xi)=y_0(\xi)$. The crossing sets specify disjoint components, with no extra corner constraint. Writing $P_f(z,s;\xi)$ for the known fundamental matrix of $M_0$, variation of constants gives the signed integral in either direction,
\begin{align}
 Y(z,\xi)&=P_f(z,z_*;\xi)y_0(\xi)+T_\xi F(z),\\
 T_\xi F(z)&=\int_{z_*}^{z}P_f(z,s;\xi)d_0(s,\xi)F(s,\xi)\,ds.
 \label{eq:volterra}
\end{align}
The integral operator is bounded on every fixed $C_z^j$ norm, uniformly in $\xi$; moving-endpoint terms involve at most $j-1$ derivatives of $F$, and all derivatives of the known kernel are bounded. Its fixed $\xi$ derivatives are bounded too. Substitution into the second equation of \eqref{eq:goursat} gives a bounded linear Banach ODE in $\xi$ through $\xi_*$ with forcing $\beta P_f y_0$. Integral iteration gives existence and uniqueness on the fixed interval in either direction. Solutions obtained in different $C_z^j$ agree by uniqueness in $C_z^0$. Smooth data yield smooth solutions. Successive differentiation in $\xi$ through order $k$ uses derivatives of $y_0$ through $k-1$. Consequently
\begin{equation}\label{eq:cap}
 \norm{F}_{C^r(z,\xi)}\le C(\norm{f_0}_{C^r}+\norm{y_0}_{C^{r-1}}),\quad
 \norm{Y}_\infty\le C(\norm{f_0}_\infty+\norm{y_0}_\infty).
\end{equation}
Fixed smooth coordinates transfer the action cap. Solve first on a slightly enlarged rectangle, then extend $F$ with a fixed cutoff equal to one near $J_+$ and supported inside the strictly mixed attained image. This preserves the actual homogeneous identities there and does not impose equations outside the stipulated region.

Put $N=n+1$. Choose $N$ equidistant centers $z_i$ on a fixed interior segment of the slice $\xi=\xi_*$ in $J$, and $N$ centers $\xi_i$ on its transverse slice $z=z_*$. With $h_z=c_z/N$, $h_\xi=c_\xi/N$ sufficiently small fixed fractions of the respective spacings, choose a smooth real bump $\chi$ supported in $(-1,1)$ with $\chi(0)=1$. For $b=(b_i)$, $\norm{b}_{\ell_\infty}\le1$, set
\begin{align}
 f_b(z)&=\lambda h_z^r\sum_i b_i\chi((z-z_i)/h_z),\\
 y_b(\xi)&=\lambda h_\xi^{r-1}\sum_i b_i\chi((\xi-\xi_i)/h_\xi)
                  (1,1)^T .
\end{align}
The supports on each slice are disjoint, so each respective $C^r$ and $C^{r-1}$ norm is at most $C\lambda$, uniformly in $b,N$. Choose fixed $\lambda>0$ sufficiently small using GR slack. Bounds \eqref{eq:cap} then give membership of every action in the same fixed cap and $K\ge\mu$. Linearity (including the fixed cutoff) gives $F_{-b}=-F_b$, $Y_{-b}=-Y_b$ on $J_+$. The actual converse proved in Section 2 holds throughout that set.

For any given finite menu, equation \eqref{eq:momentum} defines a continuous map from $b$ to the $n$ physical scalar readings, by positive denominator, uniform coefficient bounds, and the linear integral equation. Restrict to $\norm{b}_{\ell_\infty}=1$, an antipodal copy of the Euclidean sphere $S^n$. The Borsuk--Ulam theorem \cite{Borsuk} gives a point $b$ with exactly equal records for $b$ and $-b$. If $|b_i|=1$ then the prescribed independent slice data entail
\begin{align*}
 |F_b(z_i,\xi_*)-F_{-b}(z_i,\xi_*)|&=2\lambda h_z^r,\\
 |U_b(z_*,\xi_i)-U_{-b}(z_*,\xi_i)|&=2\lambda h_\xi^{r-1},\\
 |g_b(z_*,\xi_i)-g_{-b}(z_*,\xi_i)|&=2\lambda h_\xi^{r-1}.
\end{align*}
All are actual interior target points, and all three separations refer to the same exact common-record pair. A common report forces worst-case error at least half their separation for each target by the triangle inequality. This proves Theorem~\ref{thm:lower} even with positive per-sample error. It is not an application of topology to fictitious free kinetic variables: the mixed-system converse and fixed-prior family are necessary.

\section{A local pointwise physical lock and hidden regularity}
For the upper, fix the sufficiently small geometry near the density point $(1,1)$ and a small positive cap as in Theorem~\ref{thm:upper}. Let $f=g/K$, the actual friction correction. Since $VK=g=fK$, $Vg=(Vf+f^2)K$. Define
\begin{gather*}
 P_0=A-2(Vf+f^2)-4Hf,\qquad F=P_0K-A,\\
 G=f/v,\qquad P=c+\frac{\beta_1+\beta_2 f-(P_0)_\xi}{P_0},\\
 Q=\frac{cA+\beta_1-A_\xi}{P_0}.
\end{gather*}
The actual transverse identity $F_\xi=cF+\beta Y$ gives $K_\xi=PK-Q$; the longitudinal identity is $K_z=GK$. Commuting the actual mixed derivatives yields
\begin{equation}\label{eq:point}
 (P_z-G_\xi)K=Q_z-GQ,\qquad
 K=\frac{Q_z-GQ}{P_z-G_\xi},\quad F=P_0K-A
\end{equation}
where the denominators do not vanish. At GR $f=0$, $G=0$, $P_0=A$ and $P=Q=c_*=c+\beta_1/A-A_\xi/A$. Direct substitution of the known fields gives, for $t=x/y$,
\[
 c_*=-\frac{63t(2352t^2+5005t+2600)}
                {(t+1)(14t+15)(147t+200)^2}.
\]
Since $\partial_z t=(2/35)t/A_0$, its derivative at $(1,1)$ is
\[
 (c_*)_z=-64102986045/97544745946568\ne0.
\]
Choose a fixed enlarged local box on which $|(c_*)_z|$ stays bounded below, and a compact interior box $\mathcal B$ containing $J$ with margins inside $J_m$. We may take the original invariant rectangles sufficiently small once, not shrinking them with $n$ or noise.

To justify the small-cap denominator bound and the stencils, we need uniform derivative information from actual homogeneous compatibility. Put $\ell=((R-2S)/2,-3H)$. The two identities \eqref{eq:physical} give $\ell Y=p^2F_Z+F/2$. Direct calculation from \eqref{eq:fields} yields
\[
 \det\begin{pmatrix}\ell\\ V\ell+\ell(vM_0)\end{pmatrix}
 =\tfrac32 HVR\ne0.
\]
For a fixed longitudinal anchor, use two sufficiently close distinct rows $\ell(z,\xi)P_f(z,z_0;\xi)$: their determinant is nonzero to first order at the anchor, and remains bounded away from zero on a fixed smaller transverse interval. Subtract the known integral forcing of \eqref{eq:volterra} from $p^2F_Z+F/2$ at these two positions. The fixed two-row inversion yields $Y(z_0,\xi)$ uniformly bounded in transverse $C^{r-1}$ by $C\norm{F}_{C^r}$, using smooth coefficients and differentiation of the forcing integral through order $r-1$. Propagation in $z$ and a finite compact interior cover give the same bound everywhere needed. Now differentiate $Y_z=M_0Y+d_0F$ inductively in the longitudinal direction, obtaining
\begin{equation}\label{eq:anisotropic}
 \norm{\partial_z^j\partial_\xi^kY}_\infty
 \le C\norm{F}_{C^r},\quad 0\le k\le r-1,\quad j+k\le r+1.
\end{equation}
Indeed for $j\ge1$ the equation requires $F$ derivatives only to total order $j+k-1\le r$ and preceding lower longitudinal orders of $Y$. This is not a pure transverse $C^r$ bound. Product and reciprocal differentiation in the downward-closed set of indices transfer \eqref{eq:anisotropic} to $f=g/(1+U)$, since $K\ge\mu$. On a fixed small cap this is $O(M)$ including all derivatives of total order at most four ($r\ge5$).

Thus $P_0$ and $P_z-G_\xi$ in \eqref{eq:point} stay bounded away from zero for sufficiently small fixed $M$. In particular true $F$ at any sample center is a Lipschitz function, with fixed constant, of the six jets $\partial_z^a\partial_\xi^b f$, $0\le a\le2,0\le b\le1$. To compare two true laws one can subtract their quotients in \eqref{eq:point} using both actual bounded denominators; no division of raw noisy data is required.

\section{Physical microtags rather than derivative observations}
At any desired point of $\mathcal B$, use a forward microgrid of state scale $\rho>0$: $r$ nodes in $z$ and $r-1$ in $\xi$, with the uniform interior margin ensuring legality for small $\rho$. For $a=1,2$ let $D_z^a$ be the derivative at the center of the degree-$r-1$ cardinal polynomial through the $r$ longitudinal nodes, i.e. fixed weights divided by $\rho^a$. Let $D_z^0$ be evaluation. Similarly $D_\xi^1$ uses the $r-1$ transverse nodes and is exact to degree $r-2$, and $D_\xi^0$ is evaluation. The weights annihilate polynomials below differentiation order. By Taylor's formula, for smooth $u$,
\begin{align*}
 |D_z^a u|&\le C\sup|\partial_z^a u|,\\
 |D_z^a u-\partial_z^a u|&\le C\rho^{r-a}\sup|\partial_z^r u|,\\
 |D_\xi^1 u-\partial_\xi u|&\le C\rho^{r-2}\sup|\partial_\xi^{r-1}u|.
\end{align*}
The first estimate is for a genuine differentiable function, not arbitrary value errors; the $a=0$ case of evaluation is trivial.

For exact $f$, if $b=1$ split
\[
 D_z^aD_\xi^1f-\partial_z^a\partial_\xi f
 =(D_z^a-\partial_z^a)\partial_\xi f
   +D_z^a(D_\xi^1-\partial_\xi)f .
\]
The first term uses the bound on $\partial_z^r\partial_\xi f$ in \eqref{eq:anisotropic}, so is $O(\rho^{r-a})$. For the second apply the derivative-based bound of $D_z^a$ and commute the actual derivative $\partial_z^a$ with the finite transverse stencil. The resulting transverse Taylor remainder uses $\partial_z^a\partial_\xi^{r-1}f$ (allowed since $a\le2$). It costs $O(\rho^{r-2})$. For $b=0$ only longitudinal Taylor is needed. Thus every relevant jet has deterministic state truncation $O(\rho^{r-2})$, without assuming a pure transverse derivative of order $r$.

At each microstart, take actual calibrated raw values at times $t_j=c_t j\rho$, $j=1,\ldots,r+2$, with $c_t>0$ fixed small for the common legal horizon. The value at time zero is known to be zero. Along a true orbit $\xi$ is fixed, and \eqref{eq:anisotropic} gives physical time derivatives of $f$ through $r+1$ (iterate $V=v\partial_z$). Differentiating the linear equation \eqref{eq:tt} inductively, starting with the uniform solution bound, therefore gives uniform time $C^{r+3}$ for $h$. The exact known expression $f=-h''(0)-3H$ permits a raw estimator using the degree-$r+2$ cardinal time polynomial second derivative at zero. Remainder $O(\rho^{r+1})$ follows from the actual time cap, and the noise amplification is $O(\delta\rho^{-2})$. Hence each estimated $f$ value has error at most $C(\rho^{r+1}+\delta\rho^{-2})$. Now for arbitrary value errors use the ordinary $\ell^1$ norm of state stencil weights, at most $C\rho^{-(a+b)}$ and $a+b\le3$. Combined with the exact state truncation, the true six-jet error is
\begin{equation}\label{eq:jet}
 C(\rho^{r-2}+\delta\rho^{-5}).
\end{equation}
This is a fixed-size cluster of at most $C_r=r(r-1)(r+2)$ actual scalar readings per center. It differs from a low-order forward-difference design, which would require much more restrictive noise tolerance. For two consistent legal worlds use twice the sample error, and compare their two true jets; \eqref{eq:point} transfers \eqref{eq:jet} to an $F$ value difference. No derivative or kinetic coefficient is supplied as data.

\section{Three traces remove a derivative loss in the action target}
Choose two fixed close longitudinal positions $z_0,z_1$ within $\mathcal B$ and a transverse anchor $\xi_0$. Use \eqref{eq:volterra} with anchor $z_0$. Let $\Gamma(\xi)$ have rows $\beta(z_i,\xi)P_f(z_i,z_0;\xi)$, $i=0,1$. The transported determinant of Section 4 and the nonzero factor between $\beta$ and $\ell$ ensure a uniformly invertible $\Gamma$ on a fixed transverse interval after choosing close distinct positions and a fixed sufficiently small box. Denote the two values by $u(\xi)=(F(z_i,\xi))_{i=0,1}$. Let
\[
 C_d=\diag(c(z_i,\xi)),\quad E_\xi F=(\beta(z_i,\xi)T_\xi F(z_i))_{i=0,1},\quad
 R_\xi(z)=\beta(z,\xi)P_f(z,z_0;\xi)\Gamma(\xi)^{-1},
\]
and $L_\xi F=cF+\beta T_\xi F-R_\xi E_\xi F$. Reading the two exact equations for $F_\xi$ on the rows gives
\begin{align}
 y_0(\xi)&=\Gamma^{-1}(u'-C_du-E_\xi F),\\
 F_\xi&=L_\xi F+R_\xi u'-R_\xi C_d u. \label{eq:trace}
\end{align}
The operators on $C_z^0$ and finite vectors, including $R_\xi'$, are uniformly bounded, purely known functions of the geometry. Lift $F$ by $R_\xi u$:
\begin{equation}\label{eq:lift}
 \partial_\xi(F-R_\xi u)
 =L_\xi(F-R_\xi u)+(L_\xi R_\xi-R_\xi C_d-R_\xi')u .
\end{equation}
This is a bounded linear Banach ODE with no derivative of the trace data. For two legal worlds, if the two trace differences $\Delta u$ and the initial transverse trace difference $\Delta F(\cdot,\xi_0)$ have sup norms at most $e$, its difference equation through $\xi_0$ and Gronwall in both directions give $\norm{\Delta F}_\infty\le Ce$. If in addition $\norm{\Delta u'}_\infty\le e_1$, \eqref{eq:trace} and the longitudinal fundamental-matrix formula give $\norm{\Delta Y}_\infty\le C(e+e_1)$. Thus controlling the action error uses only three undifferentiated traces, while the kinetic pair uses one transverse derivative of the true trace difference.

\section{Joint budget estimate}
Sample each of the three trace intervals at $N$ equispaced nodes including endpoints. Use the fixed-size physical microcluster of Section 5 at every node with
\[
 \rho=c_\rho N^{-r/(r-2)}
\]
for a sufficiently small known fixed $c_\rho$. This requires at most $3 C_r N$ actual scalar values, all in the fixed legal margins. By \eqref{eq:jet} and \eqref{eq:point}, nodal differences of each pair of consistent laws are $O(N^{-r}+\delta N^{5r/(r-2)})$. If $\delta\le cN^{-r(r+3)/(r-2)}$ these are $O(N^{-r})$. Both true traces have uniform $C^r$ bounds. Interpolation on $r$ successive nodes within $O(r/N)$ (one-sided near endpoints) then gives sup difference $O(N^{-r})$ and first derivative difference $O(N^{-(r-1)})$: evaluate the Taylor polynomial at the nodes, scale by the spacing, and invert the uniformly separated bounded Vandermonde matrix, with the Taylor remainder also $O(N^{-r})$. There is no differentiation of noisy readings. Apply \eqref{eq:lift} and \eqref{eq:trace} and restrict to $J$.

For arbitrary sufficiently large budget $n$ and sufficiently small positive $\delta$, take
\[
 N=\min\left(\left\lfloor\frac{n}{3 C_r}\right\rfloor,
                 \left\lfloor c_{\rm mesh}\delta^{-(r-2)/(r(r+3))}\right\rfloor\right)
\]
with sufficiently small fixed $c_{\rm mesh}$, and omit the second restriction at $\delta=0$. It gives legal nodal precision in the preceding strip; small $N$ is covered by the fixed prior bound. Hence $\norm{\Delta F}_J\le CN^{-r}$ and $\norm{\Delta Y}_J\le CN^{-(r-1)}$ for arbitrary compatible legal worlds. Selecting any consistent law for an actual noisy report yields the claimed minimax upper \eqref{eq:upper}. The same fixed cap has the exact antipodal lower; at $\delta\le c n^{-r(r+3)/(r-2)}$ it matches the upper in $n$. This proves Theorem~\ref{thm:upper} without assuming any computational recovery algorithm.

\section{Scope}
The finite-menu obstruction is global over the specified fixed mixed prior and all predetermined scalar samples, but the matching upper uses a fixed box with the nonzero local holonomy coefficient and a sufficiently small action cap. The noise strip is sufficient rather than optimal, and the joint positive-noise phase, general amplitudes, adaptive/randomized designs and finitely many continuous waveform functions remain distinct questions. The results do not derive general relativity or exclude all other gravitational laws. They quantify exactly which prescribed finite scalar records can and cannot identify three genuine targets in one compatible on-shell physical model. The source diagnostic programs supplement the analytic proof with physical algebra and finite stencil checks.

\paragraph{AI assistance.} ChatGPT assisted mathematical derivation, proof checking and drafting. Exact Python checks supplement the analytic arguments. The named author is responsible for the results.

\end{document}